\documentclass[11pt]{amsart}

\usepackage{amssymb,verbatim}
\usepackage{amsmath,amsfonts}
\usepackage[mathscr]{euscript} 
\usepackage{amsthm}
\usepackage{url}
\usepackage{graphicx} 
\usepackage{enumitem} 
\usepackage{hyperref}

\hypersetup{colorlinks} 
\IfFileExists{bbm.sty}{\usepackage{bbm}}{} 
\usepackage{bm} 
\usepackage{mathrsfs} 
\usepackage{cancel} 

\usepackage[colorinlistoftodos]{todonotes}

\RequirePackage{cleveref}
\usepackage{hypcap}
\hypersetup{colorlinks=true, citecolor=darkblue, linkcolor=darkblue}
\definecolor{darkblue}{rgb}{0.0,0,0.7}
\newcommand{\darkblue}{\color{darkblue}}

\definecolor{darkred}{rgb}{0.68,0,0}
\newcommand{\darkred}{\color{darkred}}

\definecolor{darkgreen}{rgb}{0,.28,0}

\definecolor{magenta}{rgb}{.36, 0, .36}

\newcommand{\defn}[1]{\emph{\darkblue #1}}
\newcommand{\defna}[1]{\emph{\darkred #1}}

\setlist[enumerate]{
	label=\textnormal{({\roman*})},
	ref={\roman*}}

\makeatletter
\def\th@plain{%
	\thm@notefont{\normalfont\mdseries}
	\itshape 
}
\def\th@definition{%
	\thm@notefont{\normalfont\mdseries}
	\normalfont 
}
\makeatother

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}

\newtheorem*{claim*}{Claim}
\newtheorem{cor}[thm]{Corollary}

\newtheorem{conv}[thm]{Convention}

\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\numberwithin{figure}{section}
\numberwithin{equation}{section}

\def\qqq{\mathbb Q}

\def\ep{\ve}

\def\ve{\varepsilon}

\def\cB{\mathcal B}

\def\<{\langle}
\def\>{\rangle}

\def\0{{\mathbf 0}}

\def\.{\hskip.06cm}

\def\.{\hskip.06cm}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}

\hypersetup{pdftitle={Elementary algorithms for skew-symmetric matrix completion and linear matroid parity},
 pdfauthor={Igor Pak}}
\title[Skew-symmetric matrix completion and linear matroid parity]
{Elementary algorithms for skew-symmetric matrix\\
completion and linear matroid parity}
\date{December 20, 2026}

\author{Igor Pak}
\address[Igor Pak]{Department of Mathematics, UCLA, Los Angeles, CA 90095.}
\email{\texttt{pak@math.ucla.edu}}

\begin{document}

\begin{abstract}
Given a rational skew-symmetric matrix of order $n$, we add
a linear combination of $m$ skew-symmetric matrices of rank at most two
to maximize its rank.  We give two elementary deterministic algorithms.
Both change one coefficient at a time.  Following Geelen's approach
to matching, the first increases the sum of the ranks of certain
bordered matrices.  The second uses $O(mn^3)$
arithmetic operations and comparisons.  When the constant
term is zero, we find a maximum collection of independent pairs
within the same time bound.
\end{abstract}
\maketitle
\vskip-1.5cm

\section{Introduction}\label{s:intro}

\subsection{The results}
Let $n,m\ge1$ and write $[m]=\{1,\dots,m\}$.  For column vectors
$a,b\in\qqq^n$ put $a\wedge b=ab^\top-ba^\top$.
We are given a skew-symmetric $n\times n$ matrix $A_0$ over~$\qqq$
and $m$ pairs of vectors $(a_i,b_i)$ in $\qqq^n$.  For independent
variables $x_1,\ldots,x_m$, let
\begin{equation}\label{eq:pencil}
 A(x)=A_0+\sum_{i=1}^m x_i A_i,\qquad
 A_i=a_i\wedge b_i,\qquad
 R=\rank_{\qqq(x)} A(x).
\end{equation}
The \defn{generic rank} $R$ satisfies $\rank A(\xi)\le R$ for all $\xi\in\qqq^m$, since all larger minors vanish.

\begin{thm}\label{th:main}
There is a deterministic algorithm which finds
$\ep\in\{0,1\}^m$ with $\rank A(\ep)=R$ using $O(mn^3)$ arithmetic
operations and comparisons.  For rational inputs given in binary,
the algorithm takes polynomial bit time.
\end{thm}

Each $A_i$, $1\le i\le m$, has rank at most two.  Conversely, if $M$ is skew-symmetric
of rank two and $M_{ij}\ne0$, then $M=(Me_i\wedge Me_j)/M_{ij}$,
where the $e_i$ are the coordinate vectors.  Indeed, both sides
agree in rows $i,j$, which determine each column in the basis
$Me_i,Me_j$ of $\im M$.

In the \defna{linear matroid parity problem}, we seek a largest set
$S\subseteq[m]$ such that the $2|S|$ vectors $a_i,b_i$, $i\in S$,
are linearly independent.  We call these \defn{independent pairs}
and write $\nu$ for the maximum size of $S$.

\begin{cor}\label{cor:par}
If $A_0=0$, then $R=2\nu$.  A set of $\nu$ independent pairs can
be found within the time bound of Theorem~\ref{th:main}.
\end{cor}

For example, take $(e_u,e_v)$ for each edge $uv$ of a simple graph
on $[n]$, with $u<v$.  Independence means that no vertex occurs
twice, giving the \defn{maximum matching problem}.  Taking
$a_i=(u_i,0)$ and $b_i=(0,v_i)$ in a direct sum gives \defn{linear
matroid intersection}, since the two families indexed by $S$ must
each be independent~\cite{Law72}.

The rank formula and the first deterministic polynomial-time algorithm
for linear matroid parity are due to Lov\'asz~\cite{Lov79,Lov81}.
Soma~\cite{Som14} gave a deterministic $O((m+n)^4)$ algorithm for
rank maximization with arbitrary $A_0$.  Both of our algorithms use
the same elementary linear algebra.  See~$\S$\ref{s:history} for
a comparison with earlier algorithms.

\subsection{Changing one coefficient}
For the graph above with $A_0=0$, the matrix $A(x)$ is the
\defn{Tutte matrix}~\cite{Tut47}.  For a skew-symmetric matrix $M$
let $D(M)$ be the set of indices $v$ for which deleting row and
column $v$ leaves the rank unchanged.
Let $M$ be an evaluation of the Tutte matrix with values in $[n]$.
Geelen~\cite[Thm.~1.1]{Gee00} proved that changing one value in $[n]$
can increase the rank or, at fixed rank, strictly enlarge $D(M)$,
unless both the rank and $D(M)$ already agree with those of $A(x)$.

Geelen suggested a similar approach to linear matroid parity
in~\cite[p.~62]{Gee00}.  He also asked for an analogue for
\defn{mixed skew-symmetric matrices}, i.e., sums of a Tutte matrix
and a constant skew-symmetric matrix~\cite[p.~67]{Gee01}.
The following example shows why the rank and $D(M)$ no longer suffice.

\begin{ex}\label{ex:four}
In dimension four take
\[
 M(s,t)=(e_1+e_2)\wedge(e_3+e_4)+s\,e_1\wedge e_2+t\,e_3\wedge e_4.
\]
At $(0,0)$ the rank is two and $D(M(0,0))=[4]$.  The rank stays
two on both axes, although $\det M(s,t)=s^2t^2$.  Translating the
two variables gives the same obstruction at $(1,1)$.
Now adjoin the first two coordinate vectors as columns.  We have
\[
 \rank\bigl(M(0,0)\mid e_1,e_2\bigr)=3,\qquad
 \rank\bigl(M(0,1)\mid e_1,e_2\bigr)=4.
\]
Thus the larger matrix detects progress when we set $t=1$.
Setting $s=1$ next makes the original matrix nonsingular.
\end{ex}

\subsection{The two algorithms}
Write $D_i=(a_i,b_i)$ for the matrix with these two columns and
let $D_0$ have $n$ rows and no columns.  For $0\le i,j,k\le m$ put
\begin{equation}\label{eq:border}
 B_{ijk}(x)=
 \begin{pmatrix}
 A(x)&D_i&D_j\\
 D_k^\top&0&0
 \end{pmatrix},\qquad
 \Phi(\xi)=\sum_{i,j,k=0}^m\rank B_{ijk}(\xi).
\end{equation}
These $N=(m+1)^3$ \defn{bordered matrices} include $B_{000}=A$.
Indices may repeat.

\begin{thm}\label{th:local}
If $\rank A(\xi)<R$ at $\xi\in\qqq^m$, one can replace one coordinate
of $\xi$ by an integer in $[2N+1]$ so that none of the ranks
in~\eqref{eq:border} decreases and at least one increases.
\end{thm}

The first algorithm starts at zero.  Try the coordinates and the
$2N+1$ values in order.  Accept the first change increasing $\Phi$
and start again.  When no change succeeds, Theorem~\ref{th:local}
gives rank $R$.  In Example~\ref{ex:four} the values of $\Phi$ along
the indicated path are $112,122,134$.

The second algorithm uses the same idea more selectively.  It builds
a forest on the pairs and uses its edges to choose the next coordinate.
We prove Theorem~\ref{th:local} in~$\S$\ref{s:local} using the linear
algebra of~$\S\S$\ref{s:fixed}--\ref{s:forest}.  Sections~\ref{s:phase}
and~\ref{s:tests} give the faster algorithm.  Both algorithms use
$\S$\ref{s:end} to obtain a binary evaluation and recover the pairs.

\section{Keeping the matrix fixed}\label{s:fixed}

We describe a common calculation for both algorithms.
Fix a point $\xi\in\qqq^m$ and put $A=A(\xi)$, $r=\rank A$ and
$U=\im A$.

As we vary $\xi$ without changing the rank, we keep $A$ fixed by
a change of coordinates.  More precisely, we maintain an invertible
matrix $G$, initially the identity, such that
\begin{equation}\label{eq:fixed}
 G A(\xi)G^\top=A,\qquad c_i=Ga_i,\quad d_i=Gb_i,\qquad
 V_i=\langle c_i,d_i\rangle .
\end{equation}
Indeed, $G(a\wedge b)G^\top=(Ga)\wedge(Gb)$.  Thus increasing
$\xi_k$ by $t$ amounts to adding $t(c_k\wedge d_k)$ to $A$.
For the graphs and partitions below, restrict the index set to
$\{i\in[m]:A_i\ne0\}$.  Then each $V_i$ is a plane.  We keep all
$N$ terms in~$\Phi$, since $A_i=0$ need not imply $D_i=0$.

\subsection{A change of coordinates}
Choose $r$ independent columns of $A$, indexed by $P$.
The principal block $A_{P,P}$ is invertible since the corresponding
rows span the row space by skew-symmetry.  Let $H$ be its inverse
extended by zeros outside $P\times P$.  Put
\[
 [u,v]=u^\top H v,\qquad \bar v=v-AHv.
\]
Since $AH$ fixes the chosen columns and kills
$W=\langle e_j:j\notin P\rangle$, it is the projection onto $U$
along $W$.  Thus $\bar v\in W$ represents $v$ modulo $U$.
We use the same bar for subspaces.  The form $[\, ,\,]$ is alternating.
Write $[L,M]=0$ if $[u,v]=0$ for all $u\in L$, $v\in M$,
and $[L,v]=0$ if $[L,\langle v\rangle]=0$.

Suppose $V_k$ meets $U$ nontrivially.  Choose $p\ne0$ in the
intersection and $q\in V_k$ with $p\wedge q=c_k\wedge d_k$.
Put $h=Hp$, so $Ah=p$, and $\beta(u)=h^\top u=[u,p]$.  Then
\begin{equation}\label{eq:S}
 A+t(p\wedge q)=SAS^\top,\qquad
 S=I+tqh^\top,\qquad T=S^{-1}=I-fqh^\top,\quad
 f=\frac{t}{1+t\beta(q)}.
\end{equation}
Indeed, $h^\top A=-p^\top$ and $h^\top Ah=0$.
Whenever $1+t\beta(q)\ne0$, we can therefore add $t$ to $\xi_k$
and multiply $G$ and all current columns on the left by $T$.
This preserves~\eqref{eq:fixed}.  In particular, $U$ and $H$ stay fixed.

\subsection{When to stop}
For a set $C$ of indices put $E_C=\sum_{i\in C} V_i$ and
$L_C=E_C\cap U$.  The following lemma explains both how to keep the
spaces $L_C$ fixed and how to certify that the rank is maximum.

\begin{lemma}\label{lem:bound}
Suppose some indices are partitioned into classes $C$ with
\begin{equation}\label{eq:cert}
 \dim\overline{E_C}\le 1,\qquad [L_C,L_D]=0\quad(C\ne D).
\end{equation}
A change~\eqref{eq:S} at any of these indices leaves every $L_D$
unchanged provided each nonzero class image stays nonzero.
If the partition covers all indices, then $r=R$.
\end{lemma}
\begin{proof}
For $k\in C$, the plane $V_k$ meets $U$ since $\dim\overline{E_C}\le1$.
We have $TE_C=E_C$ since $q\in E_C$.  For $D\ne C$, $T$ fixes
$L_D$ pointwise since $p\in L_C$.  Thus $L_D\subseteq TE_D\cap U$.
Equality follows since $L_D$ has codimension at most one in $E_D$
and a nonzero image stays nonzero.  This also preserves~\eqref{eq:cert}.

If the partition covers all indices, start at the current point $\eta$
and increase each coordinate in turn by a fresh indeterminate $t_k$.
Work over successive rational function fields.  Since $T$ specializes
to $I$ at $t_k=0$, a nonzero image stays nonzero.  We can therefore
repeat the change for every index.  Thus $\rank A(\eta+t)=r$, which
equals $R$ by translation of the variables.
\end{proof}

\section{Finding a coefficient to change}\label{s:forest}

\subsection{Increasing the rank}\label{ss:increase}
If $\dim\overline{V_i}=2$, adding one to $\xi_i$ raises the rank by
two.  In a basis starting with a basis of $U$ followed by $c_i,d_i$,
the wedge $c_i\wedge d_i$ supplies a nonsingular block of order two
disjoint from the block of $A$ on $U$.

Call $i$ \defn{inactive} if $V_i\subseteq U$ and \defn{active} if
$w_i=\overline{V_i}$ is a line.  For each active $i$ write
\[
 V_i\cap U=\langle p_i\rangle,\qquad
 c_i\wedge d_i=p_i\wedge q_i.
\]
Scale the $q_i$ so that $\bar q_i=\bar q_k$ whenever $w_i=w_k$,
scaling the $p_i$ inversely.  Two active vertices $i,k$ form an
\defn{edge} if $[p_i,p_k]\ne0$.  These edges define a graph.

Consider a change~\eqref{eq:S} at an active vertex $k$, with
$p=p_k$, $q=q_k$ and $t\ne0$.  The identity
\begin{equation}\label{eq:T}
 Tu=u-f\beta(u)q_k,\qquad \beta(u)=[u,p_k],
\end{equation}
has two immediate consequences.
\begin{enumerate}[nosep]
\item If $ik$ is an edge with $w_i\ne w_k$, then
$\overline{Tp_i}=-f\beta(p_i)\bar q_k$ and
$\overline{Tq_i}=\bar q_i-f\beta(q_i)\bar q_k$ are independent.
Thus adding one to $\xi_i$ now raises the rank.
\item For an inactive $j$, $TV_j\cap U=V_j\cap\ker\beta$.
Thus $j$ becomes active exactly when $\beta$ is nonzero on $V_j$.
\end{enumerate}

\subsection{Using a tree}
Consider a forest of edges of this graph.  If an edge joins
distinct image lines, we can raise the rank by (i).  Otherwise the
vertices of each tree $C$ have a common image line and
\begin{equation}\label{eq:tree}
 L_C=\operatorname{span}\{p_i:i\in C\}+
 \operatorname{span}\{q_i-q_k:ik\text{ a tree edge in }C\}.
\end{equation}
Indeed, in a vector of $L_C$ the coefficients of the $q_i$ sum to
zero, and differences along a path telescope.

In the next lemma we choose changes preserving the active vertices
and the forest edges, unless we can raise the rank.  One can first
take $t$ to be an indeterminate at each change, since the required
images and pairings are nonzero at $t=0$.  We give explicit integer
choices in~$\S$\ref{s:tests}.

\begin{lemma}\label{lem:join}
Given $x\in L_C$, $y\in L_D$ with $[x,y]\ne0$ for distinct trees,
we can find an edge between them in at most two changes.
If instead $x$ pairs nontrivially with an inactive plane $V_j$,
we can make $j$ active in at most two changes.
In either case we may raise the rank earlier.
\end{lemma}
\begin{proof}
For an inactive plane take $y=c_j$ or $d_j$ with $[x,y]\ne0$.
Scan~\eqref{eq:tree} for a generator of $L_C$ pairing nontrivially
with $y$.  In the two-tree case scan the generators of $L_D$ against
the one just found.

For each difference $q_i-q_k$ in this pairing, allow $p_i$ or $p_k$
as a substitute.  Among these at most nine choices take a nonzero
pairing with the fewest differences.  If $q_i-q_k$ remains, the
opposite vector $u$ satisfies
\[
 [u,p_i]=[u,p_k]=0,\qquad [u,q_i-q_k]\ne0.
\]
Change $\xi_k$.  The new line $TV_i\cap U$ is spanned by
\begin{equation}\label{eq:v}
 \begin{aligned}
 v&=(1-f\beta(q_i))Tp_i+f\beta(p_i)Tq_i \\
  &=(1-f\beta(q_i))p_i+f\beta(p_i)(q_i-q_k).
 \end{aligned}
\end{equation}
Indeed, $q_i-q_k\in U$ and $ik$ is a tree edge.  Hence $v\in U$ and
$[u,v]=f[p_i,p_k][u,q_i-q_k]\ne0$.

Thus the new line at $i$ replaces one difference.  The opposite
vector is still available since $Tu=u$.  If $u=q_j-q_\ell$, minimality
also gives $\beta(p_j)=\beta(p_\ell)=0$.  Both endpoint lines stay
fixed and $Tq_j-Tq_\ell=u$.  Hence $Tq_j,Tq_\ell$ have equal nonzero
images, and normalizing both by the same factor preserves the difference
up to scale.

Repeat if necessary.  With no differences left
we have an edge, or a line $\langle p_i\rangle$ pairing nontrivially
with $V_j$.  In the latter case there was at most one difference,
and changing $\xi_i$ makes $j$ active if it is still inactive.
\end{proof}

\begin{ex}\label{ex:eight}
To see why two differences matter, take
\[
 A_0=e_1\wedge e_2+e_3\wedge e_4+e_5\wedge e_6,\qquad
 A_i=e_i\wedge q_i\quad(1\le i\le4)
\]
in dimension eight, where $q_1=e_7+e_5$, $q_2=e_7$,
$q_3=e_8+e_6$, $q_4=e_8$.  At $\xi=0$ the only edges are
$12$ and $34$, but $[q_1-q_2,q_3-q_4]=[e_5,e_6]=-1$.
Setting $\xi_2=1$ and then $\xi_4=1$ gives the lines spanned by
$e_1-e_5$ and $e_3-e_6$ at $1$ and $3$, respectively.
Now $13$ is an edge with distinct image lines.  Setting $\xi_1=\xi_3=1$
raises the rank from six to eight.  In fact,
$\det A(x)=(x_1x_2x_3x_4)^2$.
\end{ex}

\section{The algorithm with bordered matrices}\label{s:local}

The key step in Lemma~\ref{lem:join} replaces a difference by a vector
on a line.  We show how a bordered matrix detects this step.

\subsection{What the borders measure}
For subspaces $E,F$ put $L(E)=E\cap U$ and $L(F)=F\cap U$.
Let $D_E,D_F$ be matrices whose columns span $E,F$, respectively.
Then
\begin{equation}\label{eq:rankborder}
 \rank\begin{pmatrix}A&D_E\\D_F^\top&0\end{pmatrix}
 =r+\dim\bar E+\dim\bar F+
 \rank\left([\, ,\,]\big|_{L(E)\times L(F)}\right).
\end{equation}
The last term is the rank of the matrix of pairings in any two bases.
For~\eqref{eq:border} take $E=V_i+V_j$, $F=V_k$ in the current
coordinates, with $V_0=0$.  Indeed, applying $G$ to the first $n$
rows and $G^\top$ on the right to the first $n$ columns preserves rank
and gives these borders.

To prove~\eqref{eq:rankborder}, project the column space onto the first
$n$ coordinates.  The image is $U+E$, of dimension $r+\dim\bar E$.
The kernel has dimension $\dim D_F^\top K$, where
\[
 K=\{z:Az\in E\}=\ker A+H L(E).
\]
Indeed, $AH$ fixes $L(E)$.  The dimension of $D_F^\top K$ is the rank
of the ordinary dot product on $F\times K$, hence equals
$\dim F-\dim(F\cap K^\perp)$.  Since $(\ker A)^\perp=U$, the space
$F\cap K^\perp$ consists of the $v\in L(F)$ with $[u,v]=0$ for all
$u\in L(E)$.  This gives~\eqref{eq:rankborder}.

\subsection{Changing one coordinate}
\begin{proof}[Proof of Theorem~\ref{th:local}]
Suppose no trial has the stated property.  Fix $k$ and replace
$\xi_k$ by $\xi_k+t$, where $t$ is an indeterminate.
For each of the $N$ matrices choose a nonzero minor of its rank
over $\qqq(t)$, using $1$ for rank zero.  Each minor has degree
at most two by multilinearity, since the coefficient of $t$ has
rank at most two.  Their product is nonzero for some
$t=a-\xi_k$ with $a\in[2N+1]$.  This trial attains all the ranks
over $\qqq(t)$, each at least its value at $t=0$.
Thus by assumption all $N$ ranks over $\qqq(t)$ equal their
values at $t=0$, for every $k$.

First consider the ranks of $A(\xi)$ and of
$(A(\xi)\mid D_i)$, the latter equal to $r+\dim\overline{V_i}$.
No plane has two-dimensional image, since then we could raise $r$.
By~$\S$\ref{ss:increase}\,(i), adjacent vertices have equal image
lines, since otherwise one image could grow from a line to a plane.
By (ii), each inactive plane is orthogonal to every active $p_i$,
since otherwise its image could grow from zero to a line.

Take a spanning tree of each connected component of the graph on
active vertices.  Put all inactive indices into one more class, if any.
It remains to prove orthogonality in~\eqref{eq:cert}.
If it fails, choose a nonzero pairing between generators of distinct
classes with the fewest differences.  Use~\eqref{eq:tree} for the
trees and $c_j,d_j$ for each inactive plane $V_j$.  A nonzero pairing between two $p_i$'s would give an
edge, and the inactive planes are all in one class.  By the preceding
paragraph, at least one argument is a difference $q_i-q_k$.

Call the other argument $u$.  Take $E=V_j$ if $u$ is $p_j$ or
a column of an inactive plane $V_j$, and $E=V_j+V_\ell$ if
$u=q_j-q_\ell$.  In either case
\[
 [L(E),p_i]=[L(E),p_k]=0.
\]
Indeed, $L(E)$ is generated by individual vectors in the first case
and by $p_j,p_\ell,u$ in the second.  Pairing any of these generators
with $p_i$ or $p_k$ uses fewer differences than our chosen pairing.

Take $F=V_i$ in~\eqref{eq:rankborder}.  Its last term is zero since
$L(F)=\langle p_i\rangle$.  Now change $\xi_k$ by $t$ as above.
Since $Tu=u$, we have $u\in TE\cap U$.  Formula~\eqref{eq:v}
gives $v\in TF\cap U$ with $[u,v]\ne0$.  Thus the last term
for $TE,TF$ is positive.  Neither image dimension can decrease,
since $T$ specializes to $I$ at $t=0$.  This contradicts constancy
of the bordered rank.  Lemma~\ref{lem:bound} now gives $r=R$.
\end{proof}

In Example~\ref{ex:eight} take $E=V_3+V_4$ and $F=V_1$.
Setting $\xi_2=1$ increases the rank of $B_{341}$ from eight to
nine while the rank of $A$ stays six.

Since $\Phi\le(n+2)N$, the algorithm accepts at most $(n+2)N$
changes.  Each search takes at most $m(2N+1)$ trials of $N$ rank
computations.  The entries have polynomial bit length, so exact
elimination gives a deterministic polynomial-time algorithm.

\section{The faster algorithm}\label{s:phase}

We now avoid computing all the bordered ranks.  Start at $\xi=0$.
A \defn{phase} is the part of the algorithm at one rank $r$.
At the start of each phase set $A=A(\xi)$ and $G=I$.
Whenever a plane has two-dimensional image or we find an edge
with distinct image lines, raise the rank as in~$\S$\ref{ss:increase}
and start a new phase.  In case (i) take $t=1$ or $2$ with $S$ invertible.

We organize the active vertices in two ways.  The \emph{classes}
tell us which vertices we want to connect.  The \emph{trees} of the
forest tell us which vertices are already connected.  We first form
classes by testing orthogonality.  Once the classes satisfy
\eqref{eq:cert}, Lemma~\ref{lem:bound} lets us construct edges without
repeating these tests.

\subsection{Adding edges}\label{ss:star}
Start the forest with one vertex for each active index.  Insert a
vertex whenever a new index becomes active.  Call a vertex \defn{isolated} if it has no forest edge.
Use the following rule throughout the phase, except for the final
changes that increase the rank.

\begin{quote}
Before changing $\xi_k$, add every edge $ik$ from $k$ to an isolated
vertex $i$.  Then make the change at $k$.
\end{quote}

Here $k$ is active.  Each new edge attaches a singleton, so
the new edges form a star and create no cycle.  To join two trees by a
known edge $ik$ with $i$ isolated, simply request a change at $k$.
If neither endpoint is isolated, add $ik$ directly.
Once the two trees are joined, finish the requested change, if any,
and end this attempt.  The rule lets us count
many attachments by a single drop in dimension in~$\S$\ref{ss:count}.

\subsection{Instructions}
Keep an ordered list of pairs of classes to connect.  Start with
the empty list.  Break ties in a fixed order.  Rank increases take priority.

\smallskip
\noindent\emph{1. Form classes.}
Add all active vertices still without a class as singletons.
While $[L_C,L_D]\ne0$ for distinct classes, append a record consisting
of two indices $i\in C$, $j\in D$ as representatives, and vectors
$x\in L_C$, $y\in L_D$ with $[x,y]\ne0$.
If the image lines agree, unite the classes and continue, using
\begin{equation}\label{eq:merge}
 L_{C\cup D}=L_C+L_D+\langle q_i-q_j\rangle,\qquad i\in C,\ j\in D.
\end{equation}
This follows by taking images modulo $U$.
If the lines differ, mark this record as the last one and go directly
to Step~2.  In this case we keep the two representatives' image lines
distinct.  If no record is marked, go to Step~2 when all distinct
classes are orthogonal.

\smallskip
\noindent\emph{2. Connect the representatives.}
Delete records from the front of the list while their representatives
are in the same tree.  If the list is empty, go to Step~3.
Otherwise apply Lemma~\ref{lem:join} to the two trees of the first
record and join them by the resulting edge.  Section~\ref{s:tests}
shows how to retain a nonzero pairing for each pending record.
Delete the completed record.  Keep the classes, edges and remaining
records.  Return to Step~1 unless a record is marked, in which case
repeat Step~2.

\smallskip
\noindent\emph{3. Check inactive planes.}
If $[L_C,V_j]\ne0$ for a class $C$ and an inactive $j$, use
Lemma~\ref{lem:join} to make $j$ active and return to Step~1.
Otherwise stop and return $\xi$.

\subsection{Correctness}
When a record reaches the front, all vertices of each of its two
original classes lie in the tree of its representative.
Indeed, every earlier union has already been carried out in the
forest and we never remove edges.  Thus a nonzero pairing for the
record suffices for the two current trees, even if they have grown.
If a record is marked, its representatives cannot be connected
without finding an edge with distinct image lines.  This gives a
rank increase, so in this case we never reach Step~3.

Suppose no record is marked.  When Step~1 ends, every forest edge
is internal to a class by orthogonality.  During a single application of Lemma~\ref{lem:join}
and the addition of its edge, we change coordinates only at vertices
already active when the application began.  Lemma~\ref{lem:bound}
therefore keeps all old $L_C$ fixed.  Newly active vertices enter
the forest immediately and receive classes on the next visit to
Step~1.  Thus when the list is empty in Step~2 the classes and trees
coincide.  If Step~3 stops, put the inactive indices, if any, in one
additional class.  Its space $L_C$ is the sum of the inactive planes.  Now~\eqref{eq:cert} holds for the entire partition,
so $r=R$ by Lemma~\ref{lem:bound}.

\subsection{Number of changes}\label{ss:count}
To count the changes, consider the subspace
\begin{equation}\label{eq:Z}
 Z=\sum_{j\ {\rm inactive}} V_j+
     \operatorname{span}\{p_i:i\text{ isolated}\}\ \subseteq U.
\end{equation}

\begin{lemma}\label{lem:count}
A phase takes $O(r+1)$ coefficient changes and
$O(r+1)$ applications of Lemma~\ref{lem:join}.
\end{lemma}
\begin{proof}
Consider any change at $k$ subject to the rule in~$\S$\ref{ss:star}.
With $\beta$ as in~\eqref{eq:T}, we have
\[
 Z_{\rm new}\ \subseteq\ Z_{\rm old}\cap\ker\beta .
\]
Indeed, each old line still isolated is fixed by $T$, since we
attached every isolated neighbor of $k$.  Each old inactive plane
$V_j$ contributes just $V_j\cap\ker\beta$, whether it stays inactive
or becomes active.  If we attach an isolated vertex or a plane
becomes active, $\beta$ is nonzero on $Z_{\rm old}$.
Thus $\dim Z$ drops.  This happens at most $r$ times.

Each such change creates at most one new tree with at least two
vertices.  Hence there are at most $r$ mergers of two trees both of
size at least two.  Each application of Lemma~\ref{lem:join} ends
with a merger, an attachment, an activation or a rank increase.
It takes at most two changes and at most one more to add the edge.
This proves the bounds, allowing two final changes to raise the rank.
\end{proof}

There are at most $m$ vertex insertions and at most $m$ records,
since each unmarked record unites two classes.  Thus a phase terminates.

\section{Implementation and running time}\label{s:tests}

We show how to keep every required nonzero pairing while choosing
positive integer increments $t=O(m)$.  We use the same formula for
a plane and for a vector saved in a record.

\subsection{Representatives}\label{ss:rep}
At the start of the phase choose a linear functional $\ell$ on $W$
nonzero on each image line $w_i$ of an active vertex.
Set $\lambda(u)=\ell(\bar u)$.  For any $x,d\in\qqq^n$ put
\begin{equation}\label{eq:X}
 X(x,d)=\lambda(d)x-\lambda(x)d .
\end{equation}
When $i$ becomes active, arrange that $\lambda(d_i)\ne0$.
If needed replace $(a_i,b_i)$ by $(b_i,-a_i)$ and $(c_i,d_i)$ by
$(d_i,-c_i)$.  This preserves both wedges.  Take
\[
 p_i=X(c_i,d_i),\qquad q_i=d_i/\lambda(d_i).
\]
Since $\bar c_i,\bar d_i$ are proportional, $\bar p_i=0$.
We have $p_i\wedge q_i=c_i\wedge d_i$ and $\lambda(q_i)=1$.
Consequently equal image lines give equal $\bar q_i$.
A newly active plane has the old image line of $q_k$
by~\eqref{eq:T}, so the same $\ell$ works.  Keep each chosen
$\lambda(d_i)$ nonzero thereafter.  Thus an active plane stays active
unless its image becomes two-dimensional, in which case we increase
the rank immediately.

\subsection{Pending records}
For a record with representatives $i,j$ and vectors $x,y$, make
separate copies of $x,y$ and apply $T$ to these copies at every
change, just as for the input columns.  Keep
\begin{equation}\label{eq:pair}
 [X(x,d_i),X(y,d_j)]\ne0 .
\end{equation}
Initially $X(x,d_i)=\lambda(d_i)x$ since $x\in U$, and similarly
for $y$.  Thus~\eqref{eq:pair} holds when we create the record.

To see why this test suffices, let $C$ be the tree containing $i$
when the record reaches the front.  Both $x$ and $d_i$ belong to
$E_C$, since the original class of $i$ lies in $C$ and all its columns
underwent the same changes as $x$.  Now $\ell$ is injective on
the line $\overline{E_C}$.  Since $\lambda(X(x,d_i))=0$, we have
$X(x,d_i)\in L_C$.  The same argument applies to the other tree.
This gives exactly the two vectors needed in Lemma~\ref{lem:join}.

At intermediate steps~\eqref{eq:pair} makes sense even if the two
vectors lie outside $U$.  For the marked record choose a nonzero minor
of order two of the columns $\bar d_i,\bar d_j$ and keep it nonzero.

\subsection{Avoiding zeros}
We must keep $1+t\beta(q_k)$, the chosen $\lambda(d_i)$, the
brackets for forest edges and the tests for pending records nonzero.
Each condition amounts to avoiding the roots of a polynomial of
degree at most two.  Indeed, both $Tu$ and $X(Tx,Td)$ are affine
in $f$ by~\eqref{eq:T}, since $X(q_k,q_k)=0$.  Thus the pairings and
minors have degree at most two in $f$.  Substitute $f=t/(1+t\beta(q_k))$
and clear denominators.  Every test is nonzero at $t=0$.

To avoid the roots of $s$ nonzero polynomials of degree at most two,
start with $1,\ldots,2^b$ for the least $b\ge0$ with $2^b>2s$.
Bisect the list and count real roots with multiplicity in the two
disjoint closed intervals spanned by the halves.  For a quadratic, split at the vertex if
it lies inside the interval.  Use endpoint signs on each monotone
piece, counting a double root twice.  Keep the half with fewer roots, breaking ties
arbitrarily, and discard polynomials with no root there.
At each step the number of roots falls by at least half and remains
smaller than the number of integers.
The last integer works, and the total cost is $O(s+1)$ by geometric
summation.  Here $s=O(m)$.

To construct $\ell$, take one nonzero vector on each initial image
line.  Choose the coefficients of $\ell$ in order, keeping partial
scalar products.  At each position use the same procedure to avoid
zero for the vectors whose last nonzero entry is there.
This costs $O(mn)$ operations.

\subsection{Testing orthogonality}
Computing all pairwise brackets in Step~1 would be too costly.
Instead, list generators for each $L_C$, starting with $p_i$ for a
singleton and adding one difference at each union by~\eqref{eq:merge}.
Keep a basis $\cB$ of $\sum_C L_C$ selected from the lists.
Each basis vector retains the label of its current class.

\begin{lemma}\label{lem:basis}
If each basis vector is orthogonal to every generator outside its
class, then $[L_C,L_D]=0$ for all distinct classes.
\end{lemma}
\begin{proof}
For $x\in L_C$ and $y\in L_D$, let $x_C,y_C$ be the parts of their
basis expansions with label $C$.  Basis vectors of different labels
are mutually orthogonal.  Thus for $C\ne D$ the hypothesis gives
\[
 [x,y]=[x,y_C]=[x_C,y_C]=[x_C,y]=0.\qedhere
\]
\end{proof}

Store the brackets of the basis with all listed generators and with
both columns of each inactive pair.  For Step~1 put each nonzero
entry involving a listed generator in a queue.  Remove entries one at
a time.  Skip an entry if its labels now agree.  Otherwise it gives
the two vectors for a record.  Upon a union, insert the new generator
and enqueue the new nonzero entries.  Labels that agree never separate,
so an empty queue certifies orthogonality by Lemma~\ref{lem:basis}.
In Step~3 the stored entries for inactive planes suffice by bilinearity.

Once a record is marked, discard the lists, basis and queue.
Otherwise Lemma~\ref{lem:bound} keeps $L_C$ fixed during changes.
Leave the lists and basis unchanged.  The copies saved for records
move with the input columns.  Delete entries for newly active planes.
Planes remaining inactive are fixed pointwise by~\eqref{eq:T}, so
all retained entries remain valid.

\subsection{Cost of the orthogonality tests}
Initialization by elimination costs $O(n^3+mn^2)$.
We insert $O(m)$ generators and add at most $r$ to the basis.
Complete $\cB$ by coordinate vectors and maintain the inverse of the
resulting matrix.  This tests independence in $O(n^2)$.  If the new
generator is independent, replace a complementary column with nonzero
coefficient in its expansion and update the inverse in $O(n^2)$.

Given $Hu$, a bracket with $u$ costs $O(n)$.  Each new generator
costs $O(n^2)$ against the basis, each new basis vector $O(n^2+mn)$
against all columns.  The queue receives $O(mr)$ entries,
each pointing to the two generators so we can read their current labels.
Each union uses a basis vector, so a class without one is a singleton.
Relabel such a singleton in constant time.  At most $r$ unions join
two classes both containing basis vectors, so even relabelling all
generators at each such union costs $O(mr)$ in total.
Comparing image lines costs $O(n)$ per proposed union.
Thus the total cost of these tests in a phase is $O(n^3+mn^2)$.

\subsection{Cost of the coordinate changes}
For each of the $O(m)$ input and record columns $u$, keep $Hu$ and
$\bar u$.  By~\eqref{eq:T}, updating all three takes $O(n)$ per
column once $Hq_k$ and $\bar q_k$ are known.  Each polynomial test
takes a constant number of dot products by~\eqref{eq:X}.
Thus choosing and making a change costs $O(n^2+mn)$, including the
scan for isolated neighbors and the checks of image dimensions and
forest edges.  The two scans in Lemma~\ref{lem:join} and a scan of
the inactive entries in Step~3 each fit the same bound.
Recompute tree labels by traversing the forest after adding a star
or an edge.  Skipping a completed record then takes constant time.

By Lemma~\ref{lem:count}, the total cost per phase is
\[
 O(n^3+mn^2)+O\bigl((r+1)(n^2+mn)\bigr)=O(n^3+mn^2).
\]
After a rank increase start afresh with the new $A(\xi)$.
Since each increase is by two and $R-\rank A_0\le2m$, the total is
\begin{equation}\label{eq:total}
 O\bigl((1+\min\{m,n\})(n^3+mn^2)\bigr)=O(mn^3).
\end{equation}

\section{Binary evaluations and independent pairs}\label{s:end}

\subsection{A binary evaluation}\label{ss:binary}
Either algorithm now gives a point $\xi$ of rank $R$.
Restrict the original matrices and columns
to a nonsingular principal block $B$ of order $R$ in $A(\xi)$.
If $R=0$, take $\ep=0$.  Otherwise apply~\eqref{eq:S} with
$p=a_i$, $q=b_i$ and $h=B^{-1}a_i$.  Taking determinants gives
\[
 \det(B+tA_i)=\det B\,(1+t b_i^\top B^{-1}a_i)^2,
\]
since $\det(I+t b_i h^\top)=1+t h^\top b_i$ by multilinearity.
At least one of $t=-\xi_i$ and $t=1-\xi_i$ keeps the block nonsingular.
Repeat for every coordinate, updating $B$ each time.  This costs
$O(mn^3)$ even if we recompute the inverse.  Set $\ep_i=0$ for $A_i=0$.

\subsection{Bit complexity}
The first algorithm tries integers of size $O(m^3)$.
The second makes $O(n^2)$ increments of size $O(m)$ before the
binary evaluation.  Clearing denominators and expanding determinants
gives polynomial bit length for $A(\xi)$, its minors and the inverses
of its nonsingular principal submatrices.  We now bound the entries of $G$.

Every $T$ fixes $W$ pointwise, so $G$ does too.  Thus $G_{P,P}$
is invertible and~\eqref{eq:fixed} gives
\[
 A_{P,P}=G_{P,P}A(\xi)_{P,P}G_{P,P}^\top.
\]
In particular, $A(\xi)_{P,P}$ stays invertible throughout the phase.

The functional $\lambda G$ is uniquely determined by
its values $\ell$ on $W$ and its vanishing on $\im A(\xi)$, since
$G$ sends that space onto $U$.  The coefficients of $\ell$ are
integers of size $O(m)$.  The minor bound for this linear system
gives polynomial bit length for $\lambda G$.
Thus $p^*=G^{-1}p_k$ and $q^*=G^{-1}q_k$ have polynomial bit length
by the formulas of~$\S$\ref{ss:rep} applied to the original pair
with functional $\lambda G$.

Similarly $h^*=G^\top h$ vanishes on $W$ and satisfies
$A(\xi)h^*=p^*$ by~\eqref{eq:fixed}.  The invertible block on $P$
determines its remaining entries, again of polynomial bit length.
Finally,
\[
 TG=G\bigl(I-fq^*(h^*)^\top\bigr),\qquad
 f=t/(1+t(h^*)^\top q^*).
\]
In each phase $G$ is a product of $O(n)$ matrices of polynomial bit length.
Taking a common denominator for each factor proves the bound for
$G$ and hence for $G^{-1}$.  The same argument applies to any
sequence of changes acting on saved columns, since their product
is $G_{\rm end}G_{\rm start}^{-1}$.  All generators, basis inverses
and polynomial tests therefore have polynomial bit length.
Exact elimination and rational arithmetic with reduction to lowest
terms take polynomial bit time.  This proves Theorem~\ref{th:main}.
\hfill$\square$

\subsection{Proof of Corollary~\ref{cor:par}}
Let $A_0=0$.  Set the coefficients of any $k$ independent pairs to
one and the rest to zero.  In a basis beginning with these
columns the sum has $k$ nonsingular blocks of order two and zeros
elsewhere.  Its rank is $2k$, so $2\nu\le R$.
\newpage

Conversely, start with the nonsingular sum $B=\sum_i\ep_i A_i$
of order $R$ from~$\S$\ref{ss:binary}.  Try deleting each summand in turn.
If the sum stays nonsingular, discard the summand.  Otherwise keep
the pair and take the images of all remaining vectors in the
quotient by its span.

Let $B$ denote the current sum, $s$ its order, and suppose deletion
leaves a singular sum $C$.  Then $\rank C=s-2$, since the rank drops by at most two
and skew-symmetric matrices have even rank.  For the latter, split
off a nonsingular principal block of order two by simultaneous row
and column operations and use induction.

The removed pair and $\im C$ span the whole space since $B$ is
nonsingular.  Hence the two vectors followed by a basis of $\im C$
form a basis.  In these coordinates the first two rows and columns
of $C$ vanish.  The remaining block is nonsingular and gives the
sum in the quotient.

The final empty sum is nonsingular only in dimension zero.  Each
pair kept lowered the dimension by two, so we kept $R/2$ pairs.
Each was independent modulo the preceding pairs.  Thus all their
columns are independent, also before restricting coordinates, and
$\nu=R/2$.

There are at most $m$ deletion tests of cost $O(R^3)$ and $R/2$
quotients of cost $O(R^3+mR^2)$.  This is $O(mn^3)$ since $R\le 2m$ and $R\le n$.
To keep bit lengths polynomial, complete the original restricted
columns of all pairs kept so far to a basis with coordinate vectors.
Compute the quotient directly in this basis each time.
\hfill$\square$

\section{Historical remarks}\label{s:history}

\subsection{Linear matroid parity}
Lawler~\cite{Law72} introduced matroid parity to generalize matching
and matroid intersection.  Lov\'asz gave a min-max theorem~\cite{Lov80b}
and a deterministic polynomial-time algorithm~\cite{Lov80a,Lov81}.
Random substitution in his rank formula~\cite{Lov79} gives a randomized
algorithm.  See also~\cite{Lov89} on matrix spaces.  For faster randomized algorithms see
Cheung, Lau and Leung~\cite{CLL14} and Cheung, Kwok and Lau~\cite{CKL13}.

Suppose the vectors span $\qqq^n$.  Gabow and Stallmann's augmenting
path algorithm~\cite{GS86} takes $O(mn^3)$ operations with ordinary
elimination.  Orlin~\cite{Orl08} achieved the same bound using
the reduction to matroid intersection of Orlin and Vande Vate~\cite{OV90}.
Hamada and Iwata~\cite[Thm.~1.1]{HI26} obtained $O(mn^2\log n)$
with shortest augmenting paths and $O(mn^2)$ with fast matrix
multiplication.  For weighted parity see Iwata~\cite{Iwa13},
Pap~\cite{Pap13} and Iwata and Kobayashi~\cite{IK22}.

\subsection{Matrix completion}
Geelen~\cite{Gee99} maximized the rank of a partially specified
rectangular matrix by changing one entry at a time.  Ivanyos,
Karpinski and Saxena~\cite{IKS10} treated rank-one summands.
In Geelen's matching algorithm~\cite{Gee00} a change affects two
entries of the Tutte matrix.  Theorem~\ref{th:local} gives an
analogue for mixed skew-symmetric matrices as suggested in~\cite{Gee01},
and allows one variable to affect every off-diagonal entry.

For rank formulas in the mixed case see Murota~\cite{Mur00} and
Geelen and Iwata~\cite[Thms.~1.2 and~2.6]{GI05}.  The latter observed
that the values $\pm1$ suffice to attain the generic rank.
For successive specialization over the two-element field see Harvey,
Karger and Yekhanin~\cite[$\S$5.2]{HKY06}.

Soma~\cite{Som14} reduced~\eqref{eq:pencil} to the mixed case and
applied the linear delta-matroid parity algorithm of Geelen, Iwata
and Murota~\cite{GIM03}.  For randomized algorithms see Koana and
Wahlstr\"om~\cite{KW25}.

To see the reduction, write $D=(D_1,\dots,D_m)$ and let $J$ be
block diagonal with blocks $\left(\begin{smallmatrix}0&t_i\\-t_i&0
\end{smallmatrix}\right)$ for independent variables $t_i$.
Eliminating $J$ gives
\[
 \rank\begin{pmatrix}A_0&D\\-D^\top&J\end{pmatrix}
 =2m+\rank(A_0+DJ^{-1}D^\top)=2m+R,
\]
since the $x_i=-1/t_i$ are algebraically independent.
For $A_0=0$ see~\cite[Thm.~4.1]{GI05}.
Theorem~\ref{th:main} avoids increasing the order from $n$ to $n+2m$
and gives linear dependence on $m$ for fixed $n$.

\vskip.3cm

\textcolor{blue}{
\subsection*{AI disclaimer}
Except for mild editing by the author, this paper is fully written by 
ChatGPT-6 Pro.  Except for a few carefully chosen prompts, the author 
made no mathematical contribution to the paper and takes
no credit for obtaining them.
}

\vskip.5cm
\end{document}